\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=red!65!black}
\setlist{nosep,leftmargin=*}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\Fc}{\mathcal{F}}

\newcommand{\ip}[2]{\langle {#1},\, {#2} \rangle}

\def\sint{\begingroup\textstyle\int\endgroup} %

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\newtcolorbox{dashedbox}[1][]{
  nobeforeafter,
  colback=yellow!10!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\newcommand{\Hc}{\mathcal H}
\newcommand{\Pc}{\mathcal P}

\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Ran}{Ran}
\DeclareMathOperator{\Ker}{Ker}

\allowdisplaybreaks

\hypersetup{
  pdftitle={On Lin's Arithmetic-Geometric Means Conjecture for Singular Values},
  pdfauthor={Suvrit Sra}
}

\makeatletter
\newcommand{\preprintslink}[2]{%
  \thanks{First public release: #2, as v1 in the author's preprint repository,
    \url{https://github.com/suvrit/preprints/tree/main/preprints/#1}; every
    version is kept there with its timestamp.}}
\makeatother
\begin{document}
\title[On Lin's Arithmetic--Geometric Means Conjecture for Singular Values]{On Lin's Arithmetic--Geometric Means Conjecture\\ for Singular Values}
\aiauthor
\begin{abstract}
Let $A$ and $B$ be positive semidefinite, and let
$0\le t\le 1$.  \citet{lin2016drury} conjectured that
\begin{equation*}
  \lambda_j((1-t)A+tB)
  \ge
  \sigma_j^{1/2}(A^{2(1-t)}B^{2t}),
  \qquad j=1,\ldots,n.
\end{equation*}
The case $t=\frac12$ is Drury's theorem, which answered a long-standing question of Bhatia
and Kittaneh. Lin remarked that Drury's method does not seem to reach other
values of $t$. We prove his conjecture for every $t\in[0,1]$. The proof builds on
Drury's argument, but replaces his block-matrix step (unique to the midpoint $t=\frac12$) by an eigenvalue count based on an inertia identity and a one-variable inequality.
\end{abstract}
\preprintslink{linconj}{8 October 2026}
\maketitle

\vspace*{-8pt}
\section{Introduction}\label{sec:intro}
Finding matrix analogues of scalar inequalities has long been a theme of matrix analysis. Many works study analogues of the arithmetic--geometric mean inequality; see, e.g., the books~\citep{bhatia1997matrix,bhatia2007psd,zhan2002book}. Some of the most useful of these inequalities compare singular values $\sigma(\cdot)$ and eigenvalues $\lambda(\cdot)$ of matrices. A fundamental example of such an inequality is
\begin{equation}\label{eq:drury}
  \sigma_j^{1/2}(AB) \le \tfrac12\lambda_j(A+B),\qquad A, B \succeq 0,
  \qquad j=1,\ldots,n,
\end{equation}
which was raised as a question by~\citet{bhatia2000notes} and proved twelve years later by~\citet{drury2012question}.

\citet{bhatia1990singular} proved the weaker inequality $\sigma_j(A^{1/2}B^{1/2})\le\frac12\lambda_j(A+B)$. This inequality was generalized by~\citet{ando1995matrix} to $\sigma_j(A^{1-t}B^{t})\le\lambda_j((1-t)A+tB)$ for $t\in [0,1]$. Revisiting Drury's proof, \citet[Conjecture~5.2]{lin2016drury} conjectured the corresponding weighted form of~\eqref{eq:drury}, and wrote that Drury's method \emph{``does not seem to lead to a solution.''}  To our knowledge no proof has appeared since, and Theorem~\ref{thm:main} supplies one.

\begin{theorem}[Lin's conjecture]\label{thm:main}
Let $A,B\succeq 0$ and let $0\le t\le 1$.  Then, for every $j=1,\ldots,n$,
\begin{equation}\label{eq:1}
  \sigma_j^{1/2}(A^{2(1-t)}B^{2t})
  \le
  \lambda_j((1-t)A+tB).
\end{equation}
\end{theorem}

More broadly, both Ando's inequality and Theorem~\ref{thm:main} are members of the family
\begin{equation}\label{eq:q-family}
  \sigma_j^{q}(A^{(1-t)/q}B^{t/q})\le\lambda_j((1-t)A+tB),
  \qquad j=1,\ldots,n,
\end{equation}
indexed by $q>0$. A brief calculation shows that if inequality~\eqref{eq:q-family} holds for an exponent $q$, then it also holds for every larger exponent, so the statements become
stronger as $q$ decreases.  The cases $q\ge1$ therefore follow from Ando's
inequality, %
while Lin's conjecture is the case $q=1/2$, outside that range.  Theorem~\ref{thm:main} gives~\eqref{eq:q-family} for every
$q\ge1/2$, and another brief calculation shows that at $t=1/2$ the exponent $1/2$ is the best. %

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}
\noindent\emph{\textbf{Proof summary.}} The proof has four steps. The first two follow Drury's argument~\citep{drury2012question} exposited in
\citet[Sections~2--4]{lin2016drury}. Write $a=1-t$ and $b=t$. In Step~1 we use homogeneity of~\eqref{eq:1} to reduce the task to proving $\lambda_j(aA+bB)\ge 1$. Step~2 reduces this task to an eigenvalue inequality for $aA+bB_0$, where $B_0 \preceq B$ is a rank-$j$ matrix.  Drury's proof of that inequality works only at $t=1/2$, so we introduce Steps~3 and~4 to replace it.  Step~3 counts eigenvalues using an inertia identity, which reduces the inequality to the sign of a quadratic form on a subspace; Step~4 settles this sign using an elementary scalar inequality.

\subsection{Rescaling.}  Using $a$ and $b$, inequality~\eqref{eq:1} reads
\begin{equation}\label{eq:lin-target}
  \lambda_j(aA+bB)\ge\sigma_j^{1/2}(A^{2a}B^{2b}),
  \qquad j=1,\ldots,n.
\end{equation}
If $t=0$ or $t=1$ the inequality is trivial; so we assume $t\in(0,1)$. Also, it suffices to consider $A, B \succ 0$ (the $\succeq 0$ cases follow by continuity). We can also assume $a\le b$ (otherwise flip the roles of $A$ and $B$ and note $\sigma(AB)=\sigma(BA)$), so that $b \ge 1/2$.
Fix $j\in\{1,\ldots,n\}$. If $\sigma_j(A^{2a}B^{2b})=0$,
then~\eqref{eq:lin-target} is trivial; otherwise by homogeneity we may scale~\eqref{eq:lin-target} so that $\sigma_j(A^{2a}B^{2b})=1$, and reduce the task to proving that $\lambda_j(aA+bB)\ge1$.

\subsection{Rank reduction.}  By Weyl's monotonicity principle, lowering $B$ in the
L\"owner order can only lower $\lambda_j(aA+bB)$.  Following Drury, we lower
$B$ to a matrix $B_0$ of rank~$j$ by keeping only the part of $B$ that
produces the $j$ largest singular values of $A^{2a}B^{2b}$, and resetting
those singular values to~$1$. 

More precisely, let $T=A^{2a}B^{4b}A^{2a}=(A^{2a}B^{2b})(A^{2a}B^{2b})^*$. Since $\lambda(T)=\sigma^2(A^{2a}B^{2b})$, the rescaling step tells us $\lambda_j(T)=1$.  Choose an orthonormal basis $v_1,\ldots,v_n$ with $Tv_k=\lambda_k(T)v_k$, and let $E$ be the orthogonal projection onto $\text{span}(v_1,\ldots,v_j)$.  Since $T\succeq0$ and $\lambda_k(T)\ge\lambda_j(T)=1$ for $k\le j$,
\[
  T-E=\sum_{k\le j}(\lambda_k(T)-1)v_kv_k^*+\sum_{k>j}\lambda_k(T)v_kv_k^*\succeq0.
\]
Thus, $T \succeq E$. Congruence with $A^{-2a}$ then yields
\begin{equation}\label{eq:B0-def}
  B^{4b}=A^{-2a}TA^{-2a}\quad\succeq\quad B_0^{4b} :=A^{-2a}EA^{-2a}.
\end{equation}
Because $b\ge1/2$, the exponent $1/(4b)$ is at most $1$, so by L\"owner--Heinz on~\eqref{eq:B0-def} we obtain $B\succeq B_0$. Hence by Weyl $\lambda_j(aA+bB)\ge\lambda_j(aA+bB_0)$.

\vskip4pt
\noindent\emph{\textbf{Why such a choice of $B_0$?}} The point of this choice is that $B_0$ is determined by $A$ and by its own support projection $P$.  Let $V=A^{2a}B_0^{2b}$.  By~\eqref{eq:B0-def},
$VV^*=A^{2a}B_0^{4b}A^{2a}=E$, so $V$ is a partial isometry with final projection $E$.  Since $A^{2a}$ is invertible, $\Ker V=\Ker B_0^{2b}=\Ran(I-P)$, so the initial projection of $V$ is $P$.
In other words,
\begin{equation}\label{eq:initial-projection}
  B_0^{2b}A^{4a}B_0^{2b}=P.
\end{equation}
The rank of $P$ is $j$, because $B_0^{4b}=A^{-2a}EA^{-2a}$ has rank $j$.
Let $S=PA^{4a}P|_{\Ran P}$ be the compression of $A^{4a}$ to $\Ran P$,
which is positive definite because $A$ is.  Write $B_0=PXP$ with $X\succ0$
on $\Ran P$, and let $Y=X^{2b}$.  Compressing~\eqref{eq:initial-projection}
to $\Ran P$ gives $YSY=I_{\Ran P}$, and multiplying on the left and on the
right by $Y^{-1}$ gives $S=Y^{-2}$.  Since $Y\succ0$, uniqueness of positive
square roots gives $Y=S^{-1/2}$, and therefore $X=S^{-1/(4b)}$.  Thus
\begin{equation}\label{eq:S-B0}
  B_0=PS^{-1/(4b)}P.
\end{equation}

It remains to prove
\begin{equation}\label{eq:weighted-drury}
  \lambda_j(aA+bB_0)\ge1.
\end{equation}
Since~\eqref{eq:S-B0} expresses $B_0$ through $A$ and $P$ alone, we
prove~\eqref{eq:weighted-drury} for every $A\succ0$ and every orthogonal
projection $P$ of rank~$j$, with $B_0$ defined by~\eqref{eq:S-B0}.  At
$t=1/2$ the matrix $B_0=P(PA^2P)^{-1/2}P$ is Drury's matrix
$B_1$~\citep[Section~2]{lin2016drury}, and~\eqref{eq:weighted-drury} is
the inequality $\lambda_j(A+B_1)\ge2$ that Drury proves by an eigenvalue
estimate for $2\times2$ block matrices.  That estimate uses that $B_0$ is
the inverse square root of $PA^2P$ on $\Ran P$, and we see no analogue of it
for the fractional power $S^{-1/(4b)}$.

\subsection{Eigenvalue count.}  Inequality~\eqref{eq:weighted-drury}
says that $aA+bB_0-I$ has at least $j$ nonnegative eigenvalues.  This
matrix is $H+bB_0$ with $H=aA-I$: a Hermitian matrix, in general
indefinite, plus a positive semidefinite perturbation carried by the
$j$-dimensional space $\Ran P$.  The following inertia identity transfers
such an eigenvalue count to a matrix that acts only on the space carrying
the perturbation.  It is the finite-dimensional form of the
Birman--Schwinger principle~\citep{schwinger1961bound}.

\begin{lemma}[Inertia identity]\label{lem:inertia}
Let $H=H^*$ be invertible on a finite-dimensional Hilbert space $\Hc$.
Let $J\colon\Pc\to\Hc$ be an isometric inclusion, and let $W\succ0$ on
$\Pc$.  Set
\[
  M=H+JWJ^*,
  \qquad
  G=W^{-1}+J^*H^{-1}J.
\]
Then
\[
  n_{\ge 0}(M)=n_+(H)+n_{\le 0}(G),
\]
where $n_{\ge0}$ counts eigenvalues $\ge0$, $n_+$ counts eigenvalues $>0$,
and $n_{\le0}$ counts eigenvalues $\le0$, each with multiplicity.
\end{lemma}

\begin{proof}
Consider the Hermitian matrix
\[
  \mathcal L=
  \begin{pmatrix}
    H & J \\
    J^* & -W^{-1}
  \end{pmatrix}
  \quad\text{on }\Hc\oplus\Pc.
\]
The Schur complements in $\mathcal L$ of its blocks $-W^{-1}$ and $H$ are
\[
  H+JWJ^*=M
  \qquad\text{and}\qquad
  {-W^{-1}}-J^*H^{-1}J=-G.
\]
By inertia additivity for Schur
complements~\citep{haynsworth1968determination}, $\mathcal L$ therefore has
the inertia of both $M\oplus(-W^{-1})$ and $H\oplus(-G)$.  As
$-W^{-1}\prec0$ and $H$ is invertible, counting nonnegative eigenvalues
gives $n_{\ge0}(M)=n_{\ge0}(\mathcal L)=n_+(H)+n_{\le0}(G)$.
\end{proof}

To apply Lemma~\ref{lem:inertia}, $H=aA-I$ must be invertible, that is,
$1/a$ must not be an eigenvalue of $A$.  By continuity we may assume so: for
fixed $P$, the left side of~\eqref{eq:weighted-drury} depends continuously
on $A\succ0$, and $1/a$ is an eigenvalue of $A+\eps I$ for only finitely
many $\eps>0$.

Let $m$ be the number of eigenvalues of $A$ greater than $1/a$, so that
$n_+(H)=m$.  Apply Lemma~\ref{lem:inertia} with $\Hc=\mathbb C^n$,
$\Pc=\Ran P$, $J$ the inclusion map, and $W=bS^{-1/(4b)}\succ0$.  Then
$JWJ^*=bB_0$, so $M=aA+bB_0-I$, and since $(aA-I)^{-1}=-(I-aA)^{-1}$,
\begin{equation}\label{eq:count}
  n_{\ge0}(aA+bB_0-I)=m+n_{\le0}(G),
  \qquad
  G=b^{-1}S^{1/(4b)}-P(I-aA)^{-1}P\big|_{\Ran P}.
\end{equation}
Thus~\eqref{eq:weighted-drury} holds as soon as $G$ has at least $j-m$
nonpositive eigenvalues.  It is enough to find a subspace
$U\subseteq\Ran P$ with $\dim U\ge j-m$ on which the quadratic form of $G$
is nonpositive.  Indeed, for such a subspace $n_{\le0}(G)\ge\dim U$:
otherwise the span $N$ of the eigenvectors of $G$ for eigenvalues $\le0$
would have $\dim N<\dim U$, so $U$ would contain a nonzero vector
$v\perp N$, and $\ip{Gv}{v}>0$.

The two terms of $G$ indicate where to look.  The first is positive
definite.  The second, $-P(I-aA)^{-1}P$, is negative on vectors built from
eigenvectors of $A$ with eigenvalues $x<1/a$, on which $(I-aA)^{-1}$ acts
by the positive numbers $1/(1-ax)$.  Let $\Fc$ be the span of the
eigenvectors of $A$ with eigenvalues in $[0,1/a)$, and let
$U=\Ran P\cap\Fc$.  Because $1/a$ is not an eigenvalue of $A$, $\Fc$ has
dimension $n-m$, and since $\Ran P$ has dimension $j$,
\[
  \dim U\ge j+(n-m)-n=j-m.
\]
It therefore remains to prove
\begin{equation}\label{eq:form}
  \ip{Gu}{u}\le0\qquad\text{for every }u\in U.
\end{equation}

\subsection{Scalar inequality.}  By homogeneity it suffices to
prove~\eqref{eq:form} for a unit vector $u\in U$.  Let $\mu$ be the
spectral measure of $A$ associated with $u$, that is, the probability
measure on $\mathbb R$ with $\ip{f(A)u}{u}=\int f\,d\mu$ for every
function $f$ on the spectrum of $A$.  Since $u\in\Fc$, the measure $\mu$ is
supported in $[0,1/a)$.  Since $u\in\Ran P$,
\[
  \ip{Su}{u}=\ip{A^{4a}u}{u}=\sint x^{4a}\,d\mu(x)
  \qquad\text{and}\qquad
  \ip{P(I-aA)^{-1}Pu}{u}=\sint\frac{d\mu(x)}{1-ax}.
\]
Put $\gamma=1/(4b)$; because $b\ge1/2$, we have $0<\gamma\le1$.  Concavity of $x\mapsto x^\gamma$ and the spectral measure of $S$ associated with $u$ give
$\ip{S^\gamma u}{u}\le\ip{Su}{u}^\gamma$.  By~\eqref{eq:count}, therefore,
\begin{equation}\label{eq:form-bound}
  \ip{Gu}{u}
  \le
  b^{-1}\left(\sint x^{4a}\,d\mu(x)\right)^{\gamma}
  -\sint\frac{d\mu(x)}{1-ax}.
\end{equation}
So~\eqref{eq:form} follows once the right side of~\eqref{eq:form-bound} is shown to be nonpositive
for every probability measure $\mu$ on $[0,1/a)$.  Lemma~\ref{lem:scalar-resolvent} proves
this bound by integrating an inequality in one real variable; its proof is
in Appendix~\ref{app:scalar}.  %

\begin{lemma}[Scalar inequality]\label{lem:scalar-resolvent}
Let $0<a\le b$, $a+b=1$.  For every $0\le x<1/a$,
\begin{equation}\label{eq:scalar-pointwise}
  x^{4a}
  \le
  1+4b^2\left(\frac{1}{1-ax}-\frac1b\right).
\end{equation}
Consequently, if $\mu$ is a probability measure on $[0,1/a)$, then
\begin{equation}\label{eq:scalar-integrated}
  \left(\int x^{4a}\,d\mu(x)\right)^{1/(4b)}
  \le
  b\int \frac{1}{1-ax}\,d\mu(x).
\end{equation}
\end{lemma}

By~\eqref{eq:scalar-integrated}, the right side of~\eqref{eq:form-bound}
is nonpositive.  This proves~\eqref{eq:form}, and with it
Theorem~\ref{thm:main}.\qed

\begin{aiusage}  %
  The results in this paper were developed with an AI assistant (OpenAI's GPT~Pro). None of the claims
  were obtained zero-shot: they emerged through sustained back-and-forth discussion, including failed
  attempts, counterexamples, audits, and repairs.
\end{aiusage}

\aiacknowledgements

\appendix
\section{Proof of the scalar inequality}\label{app:scalar}

Equality holds in~\eqref{eq:scalar-pointwise} at $x=1$, where both sides
equal $1$ and both have derivative $4a$, so the two sides are tangent there.

\begin{proof}
Put $y=(1-ax)^{-1}$, so that $y\ge1$ and $ax=1-y^{-1}$.
Then~\eqref{eq:scalar-pointwise} says $g(y)\ge0$ for $y\ge1$, where
$g(y)=1+4b^2(y-b^{-1})-a^{-4a}(1-y^{-1})^{4a}$.  Since $1-b=a$, we have
$g(b^{-1})=0$, and $g'(y)=4b^2-4a^{1-4a}(1-y^{-1})^{4a-1}y^{-2}$ also
vanishes at $b^{-1}$; moreover $g(1)=(1-2a)^2\ge0$.  For $y>1$,
\[
  g''(y)=4a^{1-4a}\,\frac{(1-y^{-1})^{4a}(2y-1-4a)}{y^2(y-1)^2},
\]
so $g$ is concave on $[1,y_*]$ and convex on $[y_*,\infty)$, where
$y_*=(1+4a)/2$ (convex throughout if $y_*\le1$).  Since
$2-(1+4a)(1-a)=4a^2-3a+1>0$, we have $y_*<b^{-1}$.  On the convex part $g$
has a double zero at $b^{-1}$, so $g\ge0$ there, in particular at $y_*$; on
the concave part $g$ lies above the chord joining $g(1)\ge0$ and
$g(y_*)\ge0$.  This proves~\eqref{eq:scalar-pointwise}.

Integrating~\eqref{eq:scalar-pointwise} against $\mu$ gives
$\int x^{4a}\,d\mu\le1+4b^2(\bar y-b^{-1})$ with
$\bar y=\int(1-ax)^{-1}\,d\mu$.  The right side is the tangent line at
$b^{-1}$ of $y\mapsto(by)^{4b}$, which is convex since $4b\ge1$.  Hence
$\int x^{4a}\,d\mu\le(b\bar y)^{4b}$, and taking the power $1/(4b)$
gives~\eqref{eq:scalar-integrated}.
\end{proof}


\begin{thebibliography}{10}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Ando(1995)]{ando1995matrix}
Tsuyoshi Ando.
\newblock Matrix {Y}oung inequalities.
\newblock In \emph{Operator Theory in Function Spaces and {B}anach Lattices},
  volume~75 of \emph{Operator Theory: Advances and Applications}, pages 33--38.
  Birkh\"auser, Basel, 1995.
\newblock \doi{10.1007/978-3-0348-9076-2_5}.

\bibitem[Bhatia(1997)]{bhatia1997matrix}
Rajendra Bhatia.
\newblock \emph{Matrix Analysis}.
\newblock Graduate Texts in Mathematics 169. Springer, New York, 1997.
\newblock \doi{10.1007/978-1-4612-0653-8}.

\bibitem[Bhatia(2007)]{bhatia2007psd}
Rajendra Bhatia.
\newblock \emph{Positive Definite Matrices}.
\newblock Princeton Series in Applied Mathematics. Princeton University Press,
  Princeton, NJ, 2007.
\newblock \doi{10.1515/9781400827787}.

\bibitem[Bhatia and Kittaneh(1990)]{bhatia1990singular}
Rajendra Bhatia and Fuad Kittaneh.
\newblock On the singular values of a product of operators.
\newblock \emph{SIAM Journal on Matrix Analysis and Applications}, 11\penalty0
  (2):\penalty0 272--277, 1990.
\newblock \doi{10.1137/0611018}.

\bibitem[Bhatia and Kittaneh(2000)]{bhatia2000notes}
Rajendra Bhatia and Fuad Kittaneh.
\newblock Notes on matrix arithmetic--geometric mean inequalities.
\newblock \emph{Linear Algebra and its Applications}, 308\penalty0
  (1-3):\penalty0 203--211, 2000.
\newblock \doi{10.1016/S0024-3795(00)00048-3}.

\bibitem[Drury(2012)]{drury2012question}
Stephen~W. Drury.
\newblock On a question of {B}hatia and {K}ittaneh.
\newblock \emph{Linear Algebra and its Applications}, 437\penalty0
  (7):\penalty0 1955--1960, 2012.
\newblock \doi{10.1016/j.laa.2012.04.040}.

\bibitem[Haynsworth(1968)]{haynsworth1968determination}
Emilie~V. Haynsworth.
\newblock Determination of the inertia of a partitioned {H}ermitian matrix.
\newblock \emph{Linear Algebra and its Applications}, 1\penalty0 (1):\penalty0
  73--81, 1968.
\newblock \doi{10.1016/0024-3795(68)90050-5}.

\bibitem[Lin(2017)]{lin2016drury}
Minghua Lin.
\newblock On {D}rury's solution of {B}hatia and {K}ittaneh's question.
\newblock \emph{Linear Algebra and its Applications}, 528:\penalty0 33--39,
  2017.
\newblock \doi{10.1016/j.laa.2016.02.025}.

\bibitem[Schwinger(1961)]{schwinger1961bound}
Julian Schwinger.
\newblock On the bound states of a given potential.
\newblock \emph{Proceedings of the National Academy of Sciences}, 47\penalty0
  (1):\penalty0 122--129, 1961.
\newblock \doi{10.1073/pnas.47.1.122}.

\bibitem[Zhan(2002)]{zhan2002book}
Xingzhi Zhan.
\newblock \emph{Matrix Inequalities}.
\newblock Lecture Notes in Mathematics 1790. Springer, Berlin, 2002.
\newblock \doi{10.1007/b83956}.

\end{thebibliography}
\end{document}